\documentclass[11pt,a4paper]{amsart}

\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[margin=1.2in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\ifdefined\UseLegacyTextSymbols\UseLegacyTextSymbols\fi
\hypersetup{pdftitle={On the inverse of pi and the units of the ring of exponential periods},pdfauthor={Aymen Mouaden}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\Pexp}{\mathcal{P}_{\exp}}
\newcommand{\Per}{\mathcal{P}}
\newcommand{\Mexp}{\mathbf{M}^{\exp}}
\newcommand{\EMHS}{\mathbf{EMHS}}
\newcommand{\MHS}{\mathbf{MHS}}
\newcommand{\RB}{R_{\mathrm{B}}}
\newcommand{\RdR}{R_{\mathrm{dR}}}
\newcommand{\RH}{R_{\mathrm{H}}}
\newcommand{\comp}{\mathrm{comp}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\rd}{\mathrm{rd}}
\newcommand{\tens}{\otimes}
\newcommand{\EPC}{the exponential period conjecture}

\begin{document}

\title[The inverse of $\pi$ and exponential periods]{On the inverse of $\pi$ and the units\\ of the ring of exponential periods}

\author{Aymen Mouaden}
\address{EPFL, Lausanne, Switzerland}

\date{December 17, 2026}


\begin{abstract}
Let $\Pexp$ be the ring of exponential periods, that is, of the numbers $\int_\sigma e^{-f}\omega$ where the function $f$ and the differential form $\omega$ are algebraic and defined over~$\Qbar$. We show that the exponential period conjecture of Fres\'an and Jossen implies that $1/\pi$ is not an exponential period. More precisely, under this conjecture: the exponential periods which are algebraic over $\Qbar(\pi)$ are exactly the polynomials in $\sqrt{\pi}$ with algebraic coefficients; those which are algebraic over $\Qbar(e)$ are the $\Qbar$-linear combinations of the numbers $e^{r}$ with $r\in\Q$; the units of $\Pexp$ are the numbers $\alpha e^{\beta}$ with $\alpha,\beta$ algebraic and $\alpha\neq 0$; and two exponential motives with no weight in common have no common non-zero period, so that, for instance, $1/\Gamma(a)$ for $a\in\Q\setminus\Z$, the Bessel values $J_0(\lambda)$ for algebraic $\lambda\neq 0$, and $\gamma/\pi$ are not exponential periods. The proofs combine the torsor of periods with the weight filtration of exponential mixed Hodge structures. Unconditionally, Chudnovsky's theorems give the analogous statements inside the rings generated by the values of the gamma function at the rational numbers whose denominator divides $4$ or~$6$, and Schanuel's conjecture gives them inside the ring generated by $\sqrt{\pi}$ and by the logarithms and the exponentials of algebraic numbers.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
A \emph{period}, in the sense of Kontsevich and Zagier \cite{KZ}, is a complex number whose real and imaginary parts are values of absolutely convergent integrals of rational functions with rational coefficients over domains of $\R^n$ defined by polynomial inequalities with rational coefficients. Periods form a countable ring $\Per$ which contains $\Qbar$, the number $\pi$, the logarithms of algebraic numbers, the values of the Riemann zeta function at integers, and many other constants. It has long been expected that $\Per$ is not a field, the standard example of a period whose inverse should not be a period being~$\pi$; see \cite{KZ}, \cite[\S 2]{Fr}, and \S\ref{ss:comments} for recent announcements concerning this statement. This is the reason why the ring attached to all motives, effective or not, is $\Per[1/\pi]$ rather than~$\Per$.

Kontsevich and Zagier also introduced \emph{exponential periods} \cite[\S 4.3]{KZ}: roughly speaking, the numbers
\[
\int_\sigma e^{-f}\omega ,
\]
where $f$ is a regular function and $\omega$ an algebraic differential form on an algebraic variety defined over $\Qbar$, and where $\sigma$ is a possibly non-compact domain of integration of algebraic nature along which $e^{-f}$ decays rapidly. Two precise versions of this definition are available, the \emph{naive exponential periods} of Commelin, Habegger and Huber \cite{CHH} and the periods of the \emph{exponential motives} of Fres\'an and Jossen \cite{FJ} which involve no Tate twist; they define the same set of numbers \cite{CHH}, which we denote by $\Pexp$ (see \S\ref{ss:periods}). It is a countable $\Qbar$-subalgebra of $\C$ which contains $\Per$ and, for example, the numbers
\[
e^{\beta}\ \ (\beta\in\Qbar),\qquad \sqrt{\pi}=\int_{-\infty}^{\infty}e^{-x^{2}}\,dx,\qquad \Gamma(a)\ \ (a\in\Q\setminus\Z_{\leq 0}),\qquad \gamma=-\int_{0}^{\infty}e^{-x}\log x\,dx ,
\]
where $\gamma$ is Euler's constant, as well as the values $\pi J_0(\lambda)$ of the Bessel function $J_0$ at algebraic numbers~$\lambda$.

This note is about the following question, which I learned from Javier Fres\'an: \emph{is $1/\pi$ an exponential period?} The expected answer is negative. Two remarks about the formulation are in order.

\smallskip
\noindent\emph{The question concerns integrals, that is, effective motives.} The category of exponential motives of \cite{FJ} contains the Tate motive $\Q(1)$, whose period is $1/(2\pi i)$, and the periods of all exponential motives form the ring $\Pexp[1/\pi]$ (compare \cite[Remark~9.9]{CHH}). The question is whether the localisation $\Pexp\to\Pexp[1/\pi]$ is an isomorphism.

\smallskip
\noindent\emph{An unconditional answer seems out of reach.} Since $\Pexp$ is a $\Qbar$-algebra, the statement $1/\pi\notin\Pexp$ means that $\pi u\notin\Qbar^{\times}$ for every $u\in\Pexp$. For $u=e$ it contains the transcendence of $\pi e$, a consequence of Schanuel's conjecture, a proof of which has only just been announced (see \S\ref{ss:comments}); for $u=\gamma$ it contains the transcendence of $\pi\gamma$, whereas not even the irrationality of Euler's constant is known.

\subsection{Results}
Our results are conditional on the \emph{exponential period conjecture} of Fres\'an and Jossen \cite[Conjectures~1.3.2 and~8.2.8]{FJ}, the analogue for exponential motives of Grothendieck's period conjecture: for every exponential motive $M$ over $\Qbar$, the transcendence degree of the field generated by the periods of $M$ equals the dimension of the motivic Galois group of~$M$ (Conjecture~\ref{conj:EPC}). In the statements below, ``assume \EPC'' means that this equality holds for all exponential motives over~$\Qbar$; each proof uses it for one explicit motive. The proofs also rely on the Hodge realisation of exponential motives and on the weights of exponential mixed Hodge structures; exactly what is used is stated in Proposition~\ref{prop:weights} and discussed in Remark~\ref{rem:status}.

\begin{theorem}\label{thm:pi}
Assume \EPC. Then $1/\pi$ is not an exponential period.
\end{theorem}

Theorem~\ref{thm:pi} is a special case of Theorem~\ref{thm:alg} and of Theorem~\ref{thm:weights} below. We say that a subring $R$ of $\Pexp$ is \emph{algebraically closed in} $\Pexp$ if every element of $\Pexp$ which is algebraic over the fraction field of $R$ belongs to~$R$.

\begin{theorem}[Algebraic elements]\label{thm:alg}
Assume \EPC. Let $\beta_1,\dots,\beta_s$ be algebraic numbers $(s\geq 0)$ and let $u$ be an exponential period.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $u$ is algebraic over $\Qbar(e^{\beta_1},\dots,e^{\beta_s})$, then $u$ is a $\Qbar$-linear combination of numbers $e^{\gamma}$ with $\gamma\in\Q\beta_1+\dots+\Q\beta_s$.
\item If $u$ is algebraic over $\Qbar(\pi,e^{\beta_1},\dots,e^{\beta_s})$, then $u$ is a $\Qbar$-linear combination of numbers $\pi^{a/2}e^{\gamma}$ with $a\in\Z_{\geq 0}$ and $\gamma\in\Q\beta_1+\dots+\Q\beta_s$.
\end{enumerate}
In particular, the exponential periods which are algebraic over $\Qbar(\pi)$ are exactly the elements of $\Qbar[\sqrt{\pi}]$, and the rings $\Qbar[e^{\beta}:\beta\in\Qbar]$ and $\Qbar[\sqrt{\pi},e^{\beta}:\beta\in\Qbar]$ are algebraically closed in~$\Pexp$.
\end{theorem}

\begin{theorem}[Units]\label{thm:units}
Assume \EPC. The units of the ring $\Pexp$ are exactly the numbers $\alpha e^{\beta}$ with $\alpha\in\Qbar^{\times}$ and $\beta\in\Qbar$.
\end{theorem}

For the third statement, recall that the Hodge realisation attaches to every exponential motive $M$ a finite set of integers $w(M)$, its \emph{weights} (Definition~\ref{def:weights}). For example $w(\Q(n))=\{-2n\}$, the motive $H^1(\A^1,x^n)$ whose periods are the numbers $\Gamma(j/n)$ has $w=\{1\}$, and $w(M)\subseteq\Z_{\geq 0}$ for the motives $M$ whose periods are, by definition, the exponential periods (Proposition~\ref{prop:effective}). We write $\Per(M)$ for the $\Qbar$-vector space spanned by the periods of~$M$.

\begin{theorem}[Weights]\label{thm:weights}
Assume \EPC. Let $M_1$ and $M_2$ be exponential motives over $\Qbar$ such that $w(M_1)\cap w(M_2)=\emptyset$. Then $\Per(M_1)\cap\Per(M_2)=\{0\}$. In particular, if all the weights of $M$ are negative, then no non-zero period of $M$ is an exponential period.
\end{theorem}

Here are some concrete consequences; $I_0(z)=J_0(iz)$ denotes the modified Bessel function.

\begin{corollary}\label{cor:examples}
Assume \EPC.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item For $s\in\Q$, the number $\pi^{s}$ is an exponential period if and only if $2s$ is a non-negative integer. In particular $1/\pi$, $1/\sqrt{\pi}$, $1/\sqrt{2\pi}$, $6/\pi^{2}$ and $\sqrt[3]{\pi}$ are not exponential periods.
\item $\Pexp\cap\Qbar(\pi)=\Qbar[\pi]$ and $\Pexp\cap\Qbar(e)=\Qbar[e,e^{-1}]$. Neither $1/(\pi+1)$, nor $1/(e+1)$, nor $\tanh 1$, nor $\tan 1$ is an exponential period.
\item $\Pexp$ is not a field, and $\beta\mapsto e^{\beta}$ induces an isomorphism from $(\Qbar,+)$ onto $\Pexp^{\times}/\Qbar^{\times}$. None of the numbers $\pi$, $\sqrt{\pi}$, $e+1$, $\log 2$, $\gamma$ and $\Gamma(a)$ with $a\in\Q\setminus\Z$ is a unit of~$\Pexp$.
\item For $a\in\Q\setminus\Z$ and $\lambda\in\Qbar^{\times}$, the numbers $1/\Gamma(a)$, $\Gamma(a)/\pi$, $J_0(\lambda)$ and $I_0(\lambda)$ are not exponential periods, whereas $\pi J_0(\lambda)$ and $\pi I_0(\lambda)$ are.
\item For every integer $m\geq 1$, neither $\gamma/\pi^{m}$ nor $\log 2/\pi^{m}$ is an exponential period. Moreover $1/\gamma$ and $1/\log 2$ do not belong to $\Pexp[1/\pi]$: they are not periods of any exponential motive.
\end{enumerate}
\end{corollary}

Thus, for instance, the normalising constant $1/\sqrt{2\pi}$ of the Gaussian density, the density $6/\pi^{2}$ of the squarefree integers and the sums of the Ramanujan-type series for $1/\pi$ should not be exponential periods.

Finally, the following unconditional statement, a direct consequence of Chudnovsky's theorems on the algebraic independence of $\pi$ and $\Gamma(1/3)$, and of $\pi$ and $\Gamma(1/4)$, is the shadow of Theorems~\ref{thm:pi}--\ref{thm:units} on four explicit subrings of~$\Pexp$.

\begin{proposition}\label{prop:uncond}
Let $N\in\{2,3,4,6\}$ and let $R_N\subseteq\Pexp$ be the $\Qbar$-algebra generated by the numbers $\Gamma(a)$ with $a\in\frac{1}{N}\Z$, $a>0$. Then $R_N$ admits a grading $R_N=\bigoplus_{d\geq 0}R_N^{(d)}$ as a $\Qbar$-algebra such that $R_N^{(0)}=\Qbar$, $\pi\in R_N^{(2)}$ and $\Gamma(a)\in R_N^{(1)}$ for all $a\in\frac1N\Z_{>0}\setminus\Z$. Consequently:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $1/\pi\notin R_N$;
\item the units of $R_N$ are the non-zero algebraic numbers;
\item the elements of $R_N$ which are algebraic over $\Qbar(\pi)$ form the ring $\Qbar[\sqrt{\pi}]$ if $N$ is even, and the ring $\Qbar[\pi]$ if $N=3$.
\end{enumerate}
\end{proposition}

In the same way, Schanuel's conjecture, a proof of which has recently been announced \cite{OS}, gives the analogous statements for the subring of $\Pexp$ generated by $\sqrt{\pi}$, by the logarithms of algebraic numbers and by the exponentials of algebraic numbers (Proposition~\ref{prop:schanuel}).

\subsection{Comments}\label{ss:comments}
\emph{On the method.} The reason behind Theorem~\ref{thm:pi} is the expected one: $1/(2\pi i)$ is the period of a motive of weight $-2$, whereas the motives whose periods are the exponential periods have non-negative weights. The exponential period conjecture is what allows one to transfer this information from motives to numbers: it implies that every polynomial relation with algebraic coefficients between periods persists on a whole orbit of the connected motivic Galois group (Lemma~\ref{lem:orbit}), and this turns relations between numbers into statements about representations. The possibility of such arguments is alluded to in \cite[Example~1.1.4]{FJ}, where it is observed that $\sqrt{\pi}$ should not be a classical period, ``granted a theory of weights for periods''; Theorem~\ref{thm:weights} is one way of making this precise. The same argument, with Nori motives and Grothendieck's period conjecture, gives the statement $1/\pi\notin\Per$ for classical periods, which is presumably well known to experts in this conditional form. We do not claim any originality for the ideas; but we could not find Theorems~\ref{thm:pi}--\ref{thm:weights} in the literature.

\smallskip
\emph{Related work.} Fischler and Rivoal \cite{FR} recently proved, unconditionally, that the ring $\mathbf{E}$ of values of $E$-functions at algebraic points is not a field; they show that $e+1$ and $J_0(1)$ are not units of $\mathbf{E}$, that a quotient of two values of exponential polynomials which lies in $\mathbf{E}$ is again such a value \cite[Corollary~3.2]{FR}, and they state the conjecture that the units of $\mathbf{E}$ are the numbers $\alpha e^{\beta}$ with $\alpha\in\Qbar^{\times}$ and $\beta\in\Qbar$ \cite[Conjecture~1.2]{FR}. Theorems~\ref{thm:alg}(i) and~\ref{thm:units} are analogues of these statements for $\Pexp$, conditionally on \EPC. The two rings are different: by Corollary~\ref{cor:examples}(4), under the conjecture, $J_0(1)$ belongs to $\mathbf{E}$ but not to $\Pexp$.

At the time of writing, the corresponding statements for classical periods are the subject of manuscripts produced with AI systems in December 2026, none of which has been refereed. A manuscript released by OpenAI \cite{O} announces an orbit theorem for the periods of smooth quasi-projective varieties over number fields: every polynomial relation with algebraic coefficients between the entries of a period matrix is asserted to hold on the whole orbit of this matrix under the connected $2$-adic algebraic monodromy group. A companion manuscript \cite{OS} announces a proof of Schanuel's conjecture which relies on \cite{O}. From the orbit theorem of \cite{O}, the preprints \cite{ZY,St} deduce that the classical periods which are algebraic over $\Qbar(\pi)$ are the polynomials in $\pi$ with algebraic coefficients, so that $1/\pi\notin\Per$; the latter statement is also claimed in \cite{Go}. Theorem~\ref{thm:alg} is the analogue of the former for exponential periods. Finally, an AI-generated draft \cite{EA} claims, assuming estimates from the same series of OpenAI manuscripts, that the numbers $e^{\alpha_1},\dots,e^{\alpha_s}$ are algebraically independent over the field generated by all classical periods whenever the algebraic numbers $\alpha_1,\dots,\alpha_s$ are linearly independent over~$\Q$; in particular, $e$ would not be a classical period. I have not checked these works. None of them considers general exponential periods, or the question whether $1/\pi$ is one, and the theorems of this note do not depend on them: Schanuel's conjecture is used only in Proposition~\ref{prop:schanuel}, where it is an explicit hypothesis, and \cite{EA} only in Remark~\ref{rem:EA}. Lemma~\ref{lem:orbit} below is the conditional analogue, for exponential motives, of the orbit statement of \cite{O}, with the motivic Galois group in place of the monodromy group.

\smallskip
\emph{Organisation.} Section~\ref{s:background} recalls exponential motives, their periods, the period conjecture and the weights. Section~\ref{s:lemmas} contains the representation-theoretic lemmas and the computation of the weights of the relevant motives. The theorems are proved in Section~\ref{s:proofs}, Corollary~\ref{cor:examples} in Section~\ref{s:examples}, and Propositions~\ref{prop:uncond} and~\ref{prop:schanuel} in Section~\ref{s:uncond}. Section~\ref{s:questions} lists some questions.

\section{Exponential motives, periods and weights}\label{s:background}

Throughout, $k=\Qbar$ is the algebraic closure of $\Q$ in $\C$, and a variety is a quasi-projective variety over~$k$. References to \cite{FJ} are to the version of 11~April 2024, and references to \cite{CHH}, \cite{KS} and \cite{FSY} use the numbering of the arXiv versions (v4, v2 and v5, respectively).

\subsection{Exponential motives}\label{ss:motives}
Let $X$ be a variety, $Y\subseteq X$ a closed subvariety and $f$ a regular function on $X$. The \emph{rapid decay cohomology} of $(X,Y,f)$ is
\[
H^n_{\rd}(X,Y,f)=\varinjlim_{r\to+\infty}H^n\bigl(X(\C),\,Y(\C)\cup f^{-1}(S_r);\Q\bigr),\qquad S_r=\{z\in\C:\operatorname{Re}(z)\geq r\}.
\]
Fres\'an and Jossen construct a $\Q$-linear neutral tannakian category $\Mexp=\Mexp(k)$ of \emph{exponential motives} over $k$, with a fibre functor $\RB$ (the Betti realisation), which contains objects $H^n(X,Y,f)(i)$ for all $(X,Y,f)$ as above and all integers $n\geq 0$ and $i$, such that $\RB(H^n(X,Y,f))=H^n_{\rd}(X,Y,f)$ \cite[Definition~4.2.3, Theorem~4.4.1]{FJ}. We write $H^n(X,f)$ when $Y=\emptyset$, and $H^n(X,Y)$ when $f=0$. We shall use the following facts.

\begin{enumerate}[label=\textup{(M\arabic*)},leftmargin=*]
\item \emph{Functoriality} \cite[4.2.4]{FJ}. The functor $\RB$ is faithful, exact and conservative. A morphism $h\colon X\to X'$ with $h(Y)\subseteq Y'$ and $f'\circ h=f$ induces a morphism $h^{*}\colon H^n(X',Y',f')\to H^n(X,Y,f)$. For closed subvarieties $Z\subseteq Y\subseteq X$ there is a long exact sequence of motives
\[
\cdots\to H^{n-1}(Y,Z,f|_Y)\to H^{n}(X,Y,f)\to H^{n}(X,Z,f)\to H^{n}(Y,Z,f|_Y)\to\cdots .
\]
All these realise to the corresponding maps in rapid decay cohomology. In particular, a morphism $h^{*}$ which induces an isomorphism on rapid decay cohomology is an isomorphism of motives.
\item \emph{Tate twists and classical motives} \cite[\S 5.1]{FJ}. One sets $\Q(-1)=H^1(\Gm)$, a motive of rank one, $\Q(n)=\Q(-1)^{\tens(-n)}$ and $M(n)=M\tens\Q(n)$. The motives $H^n(X,Y)(i)$ generate a full subcategory of $\Mexp$, stable under subquotients, which is equivalent to the category of Nori motives over~$k$.
\item \emph{Periods} \cite[\S 8.2]{FJ}. There is a second fibre functor $\RdR$ with values in $k$-vector spaces (the de~Rham realisation) and an isomorphism of tensor functors
\[
\comp\colon \RdR\tens_{k}\C\ \xrightarrow{\ \sim\ }\ \RB\tens_{\Q}\C .
\]
\end{enumerate}

For an exponential motive $N$ we denote by $\langle N\rangle^{\tens}$ the tannakian subcategory generated by $N$ and by $G_N\subseteq\GL(\RB(N))$ its \emph{motivic Galois group}, the algebraic group over $\Q$ of tensor automorphisms of the restriction of $\RB$ to $\langle N\rangle^{\tens}$. It acts on $\RB(M)$ for every $M$ in $\langle N\rangle^{\tens}$, and the subobjects of $M$ correspond to the $G_N$-stable subspaces of $\RB(M)$. We write $G_N^{\circ}$ for the identity component of~$G_N$.

Three families of examples play a role below.
\begin{itemize}[leftmargin=*]
\item For $\beta\in k$, the motive $E(\beta)=H^0(\Spec k,-\beta)$ has rank one and period $e^{\beta}$, and $E(\beta)\tens E(\beta')\cong E(\beta+\beta')$ \cite[\S 12.1]{FJ}.
\item The motive $S=H^1(\A^1,x^{2})$ has rank one and period $\int_{\R}e^{-x^{2}}dx=\sqrt{\pi}$ \cite[\S 12.2]{FJ}.
\item For $n\geq 2$, the motive $H^1(\A^1,x^{n})$ has rank $n-1$, and its periods are the $\Qbar$-linear combinations of $\Gamma(1/n),\dots,\Gamma((n-1)/n)$ \cite[Example~1.1.4]{FJ}.
\end{itemize}

\subsection{Periods}\label{ss:periods}

\begin{definition}\label{def:periods}
Let $M$ be an exponential motive. A \emph{period} of $M$ is a complex number of the form $\langle\sigma,\comp(\omega)\rangle$ with $\omega\in\RdR(M)$ and $\sigma\in\RB(M)^{\vee}$. We denote by $\Per(M)\subseteq\C$ the $k$-vector space spanned by the periods of $M$. An \emph{exponential period} is a period of a motive of the form $H^n(X,Y,f)$; the set of exponential periods is denoted by~$\Pexp$.
\end{definition}

Every element of $\Per(M)$ is a period of $M^{\oplus r}$ for some $r$. If $M'$ is a subquotient of $M$ then $\Per(M')\subseteq\Per(M)$; moreover $\Per(M\oplus M')=\Per(M)+\Per(M')$, and $\Per(M\tens M')$ is spanned by the products of a period of $M$ and a period of~$M'$. If $L$ is of rank one, then $\Per(L)=k\,p$ for a non-zero number $p$, which we call \emph{the} period of $L$; it is well defined up to $k^{\times}$. The period of $\Q(-1)$ is $2\pi i$, that of $\Q(n)$ is $(2\pi i)^{-n}$.

\begin{theorem}[Commelin--Habegger--Huber]\label{thm:CHH}
The set $\Pexp$ has the following properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\Pexp$ is the set of naive exponential periods over $\Qbar$ in the sense of \cite[Definition~0.2]{CHH}, that is, of the absolutely convergent integrals $\int_G e^{-f}\omega$ where $G\subseteq\C^n$ is a closed pseudo-oriented semi-algebraic set defined over $\Qbar\cap\R$, where $f$ is a rational function and $\omega$ a rational differential form, both defined over $\Qbar$ and regular on $G$, and where $f|_G$ is proper with values in a strip $\{\operatorname{Re}(z)>r,\ |\operatorname{Im}(z)|<s\}$.
\item $\Pexp$ is a $\Qbar$-subalgebra of~$\C$.
\item Every exponential period is a period of a motive $H^n(X,Y,f)$ where $X$ is smooth and $Y$ is a divisor with strict normal crossings.
\end{enumerate}
\end{theorem}

\begin{proof}
This is contained in \cite[Theorem~12.4, Lemma~5.6 and Proposition~12.1]{CHH}.
\end{proof}

Every exponential motive is a subquotient of a finite sum of motives of the form $H^n(X,Y,f)(i)$, and twisting by $\Q(i)$ multiplies the periods by $(2\pi i)^{-i}$. Hence the periods of all exponential motives form the ring $\Pexp[1/\pi]$.

\subsection{The period conjecture}\label{ss:conj}
Let $N$ be an exponential motive. The functor which sends a $k$-algebra $R$ to the set of isomorphisms of tensor functors
\[
t\colon \RdR\tens_k R\ \xrightarrow{\ \sim\ }\ \RB\tens_{\Q}R\qquad\text{on }\langle N\rangle^{\tens}
\]
is represented by an affine $k$-variety $T_N$, the \emph{torsor of periods} of $N$. The group $G_{N}$ acts on it by $(g\cdot t)_M=g\circ t_M$, and this makes $T_N$ a torsor under $G_N\times_{\Q}k$; the comparison isomorphism is a complex point $\comp\in T_N(\C)$ \cite[8.2.3]{FJ}. For $M$ in $\langle N\rangle^{\tens}$, $\omega\in\RdR(M)$ and $\sigma\in\RB(M)^{\vee}$, the formula
\[
F_{M,\omega,\sigma}(t)=\langle\sigma,t_M(\omega)\rangle
\]
defines a regular function on $T_N$, and these functions generate $\mathcal{O}(T_N)$. By construction,
\begin{equation}\label{eq:coeff}
\begin{aligned}
F_{M,\omega,\sigma}(\comp)&=\langle\sigma,\comp(\omega)\rangle,\\
F_{M,\omega,\sigma}(g\cdot\comp)&=\langle\sigma,g\,\comp(\omega)\rangle\qquad\text{for }g\in G_N(\C).
\end{aligned}
\end{equation}
Thus the first number is a period of $M$, and the second is the value at $g$ of a matrix coefficient of the representation $\RB(M)\tens\C$ of $G_N$. Let $Z_N\subseteq T_N$ be the Zariski closure of the point $\comp$, that is, the smallest closed $k$-subvariety $Z$ such that $\comp\in Z(\C)$. Its ring of functions is the image of the evaluation map $\mathcal{O}(T_N)\to\C$ at $\comp$, the $k$-algebra generated by the periods of the objects of $\langle N\rangle^{\tens}$; its fraction field is $k(\Per(N))$ \cite[Proposition~8.1.4]{FJ}. Hence $Z_N$ is integral and
\[
\trdeg_{k}\,k(\Per(N))=\dim Z_N\leq\dim T_N=\dim G_N .
\]

\begin{conjecture}[Exponential period conjecture, {\cite[Conjecture~8.2.8]{FJ}}]\label{conj:EPC}
For every exponential motive $N$ over $\Qbar$,
\[
\trdeg_{\Qbar}\,\Qbar(\Per(N))=\dim G_N .
\]
\end{conjecture}

The conjecture is known in very few cases, for instance for sums of the motives $E(\beta)$, where it amounts to the Lindemann--Weierstrass theorem \cite[\S 12.1]{FJ}. The following consequence is the only way in which it enters our arguments.

\begin{lemma}[Orbit lemma]\label{lem:orbit}
Let $N$ be an exponential motive for which Conjecture~\ref{conj:EPC} holds, and put $G=G_N$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $Z_N(\C)=G^{\circ}(\C)\cdot\comp$.
\item If $P\in\mathcal{O}(T_N)$ satisfies $P(\comp)=0$, then $P(g\cdot\comp)=0$ for all $g\in G^{\circ}(\C)$.
\item Let $F_0,\dots,F_r\in\mathcal{O}(T_N)$ and $c_1,\dots,c_r\in\C$ be such that $F_0(g\cdot\comp)=\sum_{i=1}^{r}c_iF_i(g\cdot\comp)$ for all $g\in G^{\circ}(\C)$. If the functions $g\mapsto F_i(g\cdot\comp)$, $1\leq i\leq r$, are linearly independent over $\C$, then $c_1,\dots,c_r\in\Qbar$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $k$ is algebraically closed, $T_N$ has a $k$-point and is isomorphic to $G\times_{\Q}k$ as a variety with $G$-action. Hence $T_N$ is smooth, its connected components are irreducible of dimension $\dim G$, they remain irreducible over $\C$, and their sets of complex points are the orbits of $G^{\circ}(\C)$ on $T_N(\C)$. By the conjecture, the irreducible closed subvariety $Z_N$ has dimension $\dim G$; it is therefore a connected component of $T_N$, and $Z_N(\C)$ is the $G^{\circ}(\C)$-orbit of $\comp$.

(b) The function $P$ vanishes at $\comp$, hence on $Z_N$, hence on $Z_N(\C)$.

(c) Let $f_i$ be the restriction of $F_i$ to $Z_N$. As $Z_N(\C)$ is Zariski dense in $Z_N\times_k\C$, the ring $\mathcal{O}(Z_N)\tens_k\C$ injects into the ring of functions on $Z_N(\C)$; by (a), the hypotheses say that $f_1,\dots,f_r$ are linearly independent over $\C$ in $\mathcal{O}(Z_N)\tens_k\C$ and that $f_0=\sum c_if_i$ there. Since $f_0$ lies in $\mathcal{O}(Z_N)$ and in the $\C$-span of $f_1,\dots,f_r$, it lies in their $k$-span, and by uniqueness of the coefficients $c_i\in k$.
\end{proof}

\subsection{Weights}\label{ss:weights}
Let $\EMHS$ be the category of \emph{exponential mixed Hodge structures} of Kontsevich and Soibelman \cite[\S 4.2]{KS}: the full subcategory of the category of mixed Hodge modules on the affine line consisting of the objects whose underlying perverse sheaf has no global cohomology, with the tensor product given by additive convolution. It is a neutral tannakian category, and it contains the category $\MHS$ of mixed Hodge structures as a full tensor subcategory through a functor $\iota$ \cite[Lemma~A.12]{FSY}. There is an exact projector $\Pi$ from mixed Hodge modules on the affine line onto $\EMHS$. Each object $E$ of $\EMHS$ carries a finite increasing \emph{weight filtration} $W_{\bullet}E$ by subobjects, defined by applying $\Pi$ to the weight filtration of mixed Hodge modules \cite[\S 4.4]{KS}; an object is \emph{pure of weight $n$} if $\gr^W_mE=0$ for $m\neq n$. We use four properties.
\begin{enumerate}[label=\textup{(E\arabic*)},leftmargin=*]
\item The functors $E\mapsto\gr^W_nE$ are exact \cite[\S 4.4, Proposition~2]{KS}.
\item The tensor product of two pure objects of weights $n_1$ and $n_2$ is pure of weight $n_1+n_2$ \cite[\S 4.4, Proposition~4]{KS}, \cite[Remark~A.6]{FSY}.
\item For a mixed Hodge structure $H$, the weight filtration of $\iota(H)$ is the image under $\iota$ of that of $H$ \cite[Lemma~A.12]{FSY}.
\item If a mixed Hodge module $K$ on the affine line has weights $\geq n$ (resp. $\leq n$), then so has $\Pi(K)$ \cite[Remark~A.6]{FSY}.
\end{enumerate}

The \emph{Hodge realisation} is a faithful exact tensor functor
\[
\RH\colon\Mexp\longrightarrow\EMHS
\]
\cite[(11.5.0.1)]{FJ}. For $X$ smooth, it sends $H^n(X,f)$ to the exponential mixed Hodge structure $\Pi(\mathcal{H}^n f_{*}\Q^{H}_{X})$ attached to $(X,f)$ in \cite[\S 4.5]{KS} and \cite[Definition~A.18]{FSY} (up to the sign of $f$, which is irrelevant for weights); when $f=0$ this is the image under $\iota$ of Deligne's mixed Hodge structure on $H^n(X(\C),\Q)$ \cite[Example~A.15]{FSY}.

\begin{definition}\label{def:weights}
The set of \emph{weights} of an exponential motive $M$ is
\[
w(M)=\{n\in\Z:\gr^W_n\RH(M)\neq 0\}.
\]
\end{definition}

It is a finite set, empty only if $M=0$. For subsets $A,B\subseteq\Z$ we write $A+B=\{a+b\}$, $-A=\{-a\}$ and $d\ast A=A+\dots+A$ ($d$ summands).

\begin{proposition}\label{prop:weights}
The sets of weights of exponential motives have the following properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $0\to M'\to M\to M''\to 0$ is exact, then $w(M)=w(M')\cup w(M'')$. In particular $w(M')\subseteq w(M)$ for every subquotient $M'$ of~$M$.
\item $w(M_1\tens M_2)=w(M_1)+w(M_2)$ for non-zero $M_1$, $M_2$, and $w(M^{\vee})=-w(M)$.
\item $w(\Q(n))=\{-2n\}$ for all $n\in\Z$.
\item If $X$ is smooth, then $w(H^n(X,f))\subseteq\{n,n+1,n+2,\dots\}$. If moreover $f\colon X\to\A^1$ is proper, then $w(H^n(X,f))\subseteq\{n\}$.
\item $w(E(\beta))=\{0\}$ for all $\beta\in k$, and $w(S)=\{1\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) follows from (E1) and the exactness of $\RH$. For (b), let $E_1,E_2$ be non-zero objects of $\EMHS$. By (E1) and the exactness of the tensor product, $E_1\tens E_2$ has a finite filtration whose graded pieces are the objects $\gr^W_aE_1\tens\gr^W_bE_2$, which by (E2) are pure of weight $a+b$ and are non-zero exactly when both factors are; so the set of weights of $E_1\tens E_2$ is the sum of those of $E_1$ and $E_2$. If $E$ is pure of weight $n$ and $E'\subseteq E^{\vee}$ is a non-zero pure subobject of weight $b$, the restriction $E\tens E'\to\mathbf{1}$ of the evaluation map is non-zero, hence surjective, between pure objects of weights $n+b$ and $0$, so $b=-n$; the same argument applied to quotients of $E^{\vee}$ and to the coevaluation shows that $E^{\vee}$ is pure of weight $-n$. The general case follows by d\'evissage. Since $\RH$ is a tensor functor, this gives~(b).

(c) By (E3), $\RH(\Q(-1))=\iota(H^1(\Gm))$ is pure of weight $2$; now use (b).

(d) We may assume that $X$ is connected of dimension $d$. Then $\Q^H_X[d]$ is a pure Hodge module of weight $d$, and direct images do not decrease weights \cite[(4.5.2)]{Sa}: the mixed Hodge module $\mathcal{H}^nf_{*}\Q^H_X$ has weights $\geq n$. If $f$ is proper, $f_{*}=f_{!}$ does not increase weights either, so that this module is pure of weight $n$. The claims follow from (E4); compare \cite[Proposition~A.19]{FSY} and \cite[Example~11.9.5]{FJ}.

(e) A function on a point is proper, so $w(E(\beta))=\{0\}$ by (d). The function $x^{2}$ on $\A^1$ is finite, hence proper, so $w(S)=\{1\}$.
\end{proof}

\begin{remark}\label{rem:status}
The existence of $\RH$ as an exact tensor functor is stated in \cite[\S 11.5]{FJ} and used there repeatedly, for example in the proof of \cite[Proposition~12.8.7]{FJ}. It should be obtained from Nori's universal property \cite[4.2.6]{FJ} applied to the cohomology theory $(X,Y,f)\mapsto H^n_{\EMHS}(X,Y,f)$ with values in $\EMHS$ of \cite[\S 4.5]{KS}, whose K\"unneth isomorphisms should account for the compatibility with tensor products. In the version of \cite{FJ} available to me, Chapter~11 is not in final form: the construction is not written out, and some proofs of \S 11.9 are incomplete, in particular that of Theorem~11.9.7, according to which the weight filtration of $\RH(M)$ is induced by a filtration of $M$ by submotives. For this reason the arguments below are organised so as to use only Proposition~\ref{prop:weights}. In particular we never use that the weight filtration is motivic, nor that simple motives are pure; this is why we work with the sets $w(M)$. The properties (E1)--(E4) of exponential mixed Hodge structures are proved in \cite{KS} and \cite{FSY}. A reader who prefers to do so may regard the existence of $\RH$ with the properties stated before Definition~\ref{def:weights} as a second standing hypothesis.
\end{remark}

\section{Lemmas}\label{s:lemmas}

\subsection{Matrix coefficients}
Let $H$ be a linear algebraic group over $\C$. It acts on $\mathcal{O}(H)$ by right translation, $(h\cdot\phi)(g)=\phi(gh)$. For $\phi\in\mathcal{O}(H)$ we denote by $R(\phi)$ the span of the translates $h\cdot\phi$, $h\in H(\C)$; it is a finite-dimensional representation of~$H$. By a \emph{constituent} of a finite-dimensional representation we mean a simple subquotient.

\begin{lemma}\label{lem:coeff}
Let $V$ be a finite-dimensional representation of $H$, let $v\in V$ and $\sigma\in V^{\vee}$, and put $\phi(g)=\langle\sigma,gv\rangle$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $R(\phi)$ is isomorphic to a subquotient of $V$.
\item If $\phi=\sum_{\psi\in\Psi}c_{\psi}\psi$ for a finite set $\Psi$ of characters of $H$ and non-zero $c_{\psi}\in\C$, then every $\psi\in\Psi$ is a constituent of~$V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map $V\to\mathcal{O}(H)$, $x\mapsto(g\mapsto\langle\sigma,gx\rangle)$, is $H$-equivariant, and $R(\phi)$ is the image of the subrepresentation of $V$ generated by~$v$. (b) Distinct characters are linearly independent, and each line $\C\psi$ is stable under translations, with $H$ acting through $\psi$. Hence $R(\phi)$ is a subrepresentation of $\bigoplus_{\psi\in\Psi}\C\psi$ containing an element whose components are all non-zero, so $R(\phi)=\bigoplus_{\psi\in\Psi}\C\psi$; conclude by (a).
\end{proof}

\begin{lemma}\label{lem:clifford}
Let $G$ be a linear algebraic group over $\Q$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $V$ is a semisimple representation of $G$ over $\Q$, then $V\tens\C$ is a semisimple representation of $G^{\circ}_{\C}$.
\item Let $V_1$, $V_2$ be semisimple representations of $G$ over $\Q$ such that the representations $V_1\tens\C$ and $V_2\tens\C$ of $G^{\circ}_{\C}$ have a common constituent. Then $(V_1^{\vee}\tens V_2)^{G^{\circ}}$ is a non-zero $G$-stable subspace of $V_1^{\vee}\tens V_2$, on which $G$ acts through the finite group $G/G^{\circ}$.
\item Let $\theta\colon G\to\Gm$ be a character defined over $\Q$, let $d\geq 1$, and let $\psi$ be a character of $G^{\circ}_{\C}$ such that $\psi^{d}=\theta|_{G^{\circ}}$. If $V$ is a simple representation of $G$ over $\Q$ such that $\psi$ is a constituent of the representation $V\tens\C$ of $G^{\circ}_{\C}$, then $G^{\circ}$ acts on $V$ through~$\psi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The image of $G$ in $\GL(V)$ has a faithful semisimple representation, hence is reductive; so is the image of $G^{\circ}_{\C}$, and representations of reductive groups in characteristic zero are semisimple.

(b) By (a), a common constituent is a direct summand of both, so $\Hom_{G^{\circ}_{\C}}(V_1\tens\C,V_2\tens\C)\neq 0$. This space is $(V_1^{\vee}\tens V_2)^{G^{\circ}}\tens\C$, because invariants commute with extension of scalars. The invariants of the normal subgroup $G^{\circ}$ form a $G$-stable subspace.

(c) Two characters of the connected group $G^{\circ}_{\C}$ with the same $d$-th power differ by a character of finite order, which is trivial. Therefore $\psi$ is the unique character of $G^{\circ}_{\C}$ with $\psi^{d}=\theta|_{G^{\circ}}$. It follows that $\psi$ is invariant under conjugation by $G(\C)$ and under $\operatorname{Aut}(\C/\Q)$; in particular it is defined over $\Q$. The subspace $V^{\psi}=\{v\in V:gv=\psi(g)v\text{ for all }g\in G^{\circ}\}$ is thus defined over $\Q$ and $G$-stable, and it is non-zero since, by (a), $\psi$ is a direct summand of $V\tens\C$. As $V$ is simple, $V^{\psi}=V$.
\end{proof}

\subsection{Motives with finite Galois group}

\begin{lemma}\label{lem:finite}
Let $F$ be a non-zero exponential motive whose motivic Galois group is finite. Then $w(F)=\{0\}$.
\end{lemma}

\begin{proof}
The category $\langle F\rangle^{\tens}$ is equivalent to the category of representations of the finite group scheme $G_F$; it is semisimple and has finitely many simple objects up to isomorphism. Let $\Omega$ be the union of their sets of weights, a finite set. By Proposition~\ref{prop:weights}(a), $w(M)\subseteq\Omega$ for every object $M$ of $\langle F\rangle^{\tens}$, in particular for $M=F^{\tens n}$, $n\geq 1$. By Proposition~\ref{prop:weights}(b), $w(F^{\tens n})=n\ast w(F)$ contains $n\min w(F)$ and $n\max w(F)$. Since $\Omega$ is finite, $\min w(F)=\max w(F)=0$.
\end{proof}

\begin{lemma}\label{lem:common}
Let $N$ be an exponential motive, $G=G_N$, and let $M_1$, $M_2$ be objects of $\langle N\rangle^{\tens}$. Suppose that a simple representation $U$ of $G^{\circ}_{\C}$ is a constituent of both $\RB(M_1)\tens\C$ and $\RB(M_2)\tens\C$. Then there exist simple subquotients $A_1$ of $M_1$ and $A_2$ of $M_2$ such that $U$ is a constituent of $\RB(A_1)\tens\C$ and of $\RB(A_2)\tens\C$; and for any such $A_1$, $A_2$ we have $w(A_1)\cap w(A_2)\neq\emptyset$. In particular $w(M_1)\cap w(M_2)\neq\emptyset$.
\end{lemma}

\begin{proof}
The existence of $A_1$ and $A_2$ follows from the Jordan--H\"older theorem applied to composition series of $M_1$ and $M_2$ in $\langle N\rangle^{\tens}$. By Lemma~\ref{lem:clifford}(b), applied to the simple representations $\RB(A_1)$ and $\RB(A_2)$ of $G$, the motive $A_1^{\vee}\tens A_2$ has a non-zero subobject $F$ on which $G$ acts through $G/G^{\circ}$; its Galois group is finite. By Lemma~\ref{lem:finite} and Proposition~\ref{prop:weights}, $\{0\}=w(F)\subseteq w(A_1^{\vee}\tens A_2)=w(A_2)-w(A_1)$.
\end{proof}

\subsection{The motives whose periods are the exponential periods}
Let $X$ be a smooth variety and let $Y_1,\dots,Y_r$ be smooth closed subvarieties of $X$ such that for every $I\subseteq\{1,\dots,r\}$ the intersection $Y_I=\bigcap_{i\in I}Y_i$ is smooth, with $Y_{\emptyset}=X$. This is the case if $Y=Y_1\cup\dots\cup Y_r$ is a divisor with strict normal crossings and the $Y_i$ are its irreducible components.

\begin{lemma}\label{lem:strata}
With this notation, let $f$ be a regular function on $X$. Every simple subquotient of $H^n(X,Y,f)$ is isomorphic to a subquotient of $H^{n-|I|}(Y_I,f|_{Y_I})$ for some $I\subseteq\{1,\dots,r\}$ with $|I|\leq n$.
\end{lemma}

\begin{proof}
We argue by induction on $r$, the case $r=0$ being trivial. Let $r\geq 1$ and $Y'=Y_2\cup\dots\cup Y_r$. By (M1) applied to $Y'\subseteq Y\subseteq X$, the sequence
\[
H^{n-1}(Y,Y',f)\longrightarrow H^n(X,Y,f)\longrightarrow H^n(X,Y',f)
\]
is exact, so that every simple subquotient of the middle term is a subquotient of one of the outer terms. The inclusion of pairs $(Y_1,Y_1\cap Y')\to(Y,Y')$ induces a morphism $H^{n-1}(Y,Y',f)\to H^{n-1}(Y_1,Y_1\cap Y',f)$ which is an isomorphism on rapid decay cohomology by excision, hence an isomorphism of motives. It remains to apply the induction hypothesis to $(X;Y_2,\dots,Y_r)$ in degree $n$ and to $(Y_1;Y_1\cap Y_2,\dots,Y_1\cap Y_r)$ in degree $n-1$.
\end{proof}

\begin{proposition}\label{prop:effective}
Let $X$ be a smooth variety, $Y\subseteq X$ a divisor with strict normal crossings, $f$ a regular function on $X$, and $M=H^n(X,Y,f)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $w(M)\subseteq\Z_{\geq 0}$.
\item Every simple subquotient $A$ of $M$ such that $0\in w(A)$ is isomorphic to $E(\beta)$ for some $\beta\in k$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $A$ be a simple subquotient of $M$. By Lemma~\ref{lem:strata}, $A$ is a subquotient of $H^m(Z,f|_Z)$ for a smooth variety $Z$ and some $m\geq 0$, and then $w(A)\subseteq\{m,m+1,\dots\}$ by Proposition~\ref{prop:weights}(a),(d). This proves (a), since $w(M)$ is the union of the sets $w(A)$. If $0\in w(A)$, then $m=0$. Now $H^0(Z,f|_Z)$ is the direct sum of the motives $H^0(Z_c,f|_{Z_c})$, where $Z_c$ runs through the connected components of $Z$. If $f$ is not constant on $Z_c$, then $f^{-1}(S_r)\cap Z_c\neq\emptyset$ for all $r$ and $H^0_{\rd}(Z_c,f)=0$. If $f$ is constant on $Z_c$, with value $-\beta$, the structure morphism $Z_c\to\Spec k$ induces a morphism $E(\beta)=H^0(\Spec k,-\beta)\to H^0(Z_c,f)$ which is an isomorphism on rapid decay cohomology, hence an isomorphism by (M1). Therefore $A$ is a simple subquotient of a direct sum of motives $E(\beta)$ of rank one, and is isomorphic to one of them.
\end{proof}

\section{Proofs of the theorems}\label{s:proofs}

In this section we assume \EPC. We use the notation of \S\ref{ss:conj}; in particular, for a motive $N$ and $g\in G_N^{\circ}(\C)$ the values $F_{M,\omega,\sigma}(g\cdot\comp)$ are given by~\eqref{eq:coeff}.

\subsection{Proof of Theorem \ref{thm:weights}}
Let $\theta$ be a non-zero element of $\Per(M_1)\cap\Per(M_2)$. Replacing $M_i$ by $M_i^{\oplus r_i}$, which does not change $w(M_i)$, we may assume that $\theta=\langle\sigma_i,\comp(\omega_i)\rangle$ is a period of $M_i$ for $i=1,2$. Let $N=M_1\oplus M_2$ and $G=G_N$. The function $P=F_{M_1,\omega_1,\sigma_1}-F_{M_2,\omega_2,\sigma_2}$ on $T_N$ vanishes at $\comp$. By Lemma~\ref{lem:orbit}(b) and~\eqref{eq:coeff},
\[
\langle\sigma_1,g\,\comp(\omega_1)\rangle=\langle\sigma_2,g\,\comp(\omega_2)\rangle\qquad\text{for all }g\in G^{\circ}(\C).
\]
Let $\phi\in\mathcal{O}(G^{\circ}_{\C})$ be this function. Since $\phi(1)=\theta\neq 0$, the representation $R(\phi)$ of $G^{\circ}_{\C}$ is non-zero, and by Lemma~\ref{lem:coeff}(a) it is a subquotient of both $\RB(M_1)\tens\C$ and $\RB(M_2)\tens\C$. These two representations therefore have a common constituent, and Lemma~\ref{lem:common} gives $w(M_1)\cap w(M_2)\neq\emptyset$, a contradiction.

For the last assertion, let $u$ be a non-zero exponential period. By Theorem~\ref{thm:CHH}(c), $u$ is a period of a motive $M_2=H^n(X,Y,f)$ with $X$ smooth and $Y$ a divisor with strict normal crossings, and $w(M_2)\subseteq\Z_{\geq 0}$ by Proposition~\ref{prop:effective}(a). If all the weights of $M$ are negative, the first assertion shows that $u\notin\Per(M)$. \qed

\subsection{Proof of Theorem \ref{thm:pi}}
The number $1/(2\pi i)$ is the period of $\Q(1)$, and $w(\Q(1))=\{-2\}$ by Proposition~\ref{prop:weights}(c). By Theorem~\ref{thm:weights} it is not an exponential period; since $2i\in\Qbar$, neither is $1/\pi$. Alternatively, $1/\pi$ is algebraic over $\Qbar(\pi)$ and does not belong to $\Qbar[\sqrt{\pi}]$, because $\sqrt{\pi}$ is transcendental; so Theorem~\ref{thm:pi} also follows from Theorem~\ref{thm:alg}. \qed

\subsection{Proof of Theorem \ref{thm:units}}
The numbers $\alpha e^{\beta}$ are units of $\Pexp$. Conversely, let $u,u'\in\Pexp$ with $uu'=1$. By Theorem~\ref{thm:CHH}(c) we can write $u=\langle\sigma,\comp(\omega)\rangle$ and $u'=\langle\sigma',\comp(\omega')\rangle$ as periods of motives $M=H^n(X,Y,f)$ and $M'=H^{n'}(X',Y',f')$ with $X$, $X'$ smooth and $Y$, $Y'$ divisors with strict normal crossings. Let $N=M\oplus M'$, $G=G_N$, and
\[
\phi(g)=\langle\sigma,g\,\comp(\omega)\rangle,\qquad \phi'(g)=\langle\sigma',g\,\comp(\omega')\rangle\qquad(g\in G^{\circ}(\C)).
\]
The function $F_{M,\omega,\sigma}F_{M',\omega',\sigma'}-1$ vanishes at $\comp$, so $\phi\phi'=1$ on $G^{\circ}(\C)$ by Lemma~\ref{lem:orbit}(b). Thus $\phi$ is an invertible regular function on the connected group $G^{\circ}_{\C}$. By a theorem of Rosenlicht \cite{Ro}, $\phi=u\,\psi$ for a character $\psi$ of $G^{\circ}_{\C}$, where $u=\phi(1)$; then $\phi'=u^{-1}\psi^{-1}$.

By Lemma~\ref{lem:coeff}(b), $\psi$ is a constituent of $\RB(M)\tens\C$ and $\psi^{-1}$ is a constituent of $\RB(M')\tens\C$; equivalently, $\psi^{-1}$ is a common constituent of $\RB(M^{\vee})\tens\C$ and $\RB(M')\tens\C$. By Lemma~\ref{lem:common} there are simple subquotients $A$ of $M$ and $A'$ of $M'$ such that $\psi$ is a constituent of $\RB(A)\tens\C$, and such that $w(A^{\vee})\cap w(A')\neq\emptyset$, that is, $0\in w(A)+w(A')$. Since $w(A)$ and $w(A')$ consist of non-negative integers by Proposition~\ref{prop:effective}(a), we get $0\in w(A)$, and Proposition~\ref{prop:effective}(b) shows that $A\cong E(\beta)$ for some $\beta\in k$. In particular $A$ has rank one, so that $\psi$ is the restriction to $G^{\circ}$ of the character by which $G$ acts on $\RB(A)$.

Choose generators $\omega_A$ of $\RdR(A)$ and $\sigma_A$ of $\RB(A)^{\vee}$, and let $p_A=\langle\sigma_A,\comp(\omega_A)\rangle$; we have $p_A\in k^{\times}e^{\beta}$. By~\eqref{eq:coeff}, $F_{A,\omega_A,\sigma_A}(g\cdot\comp)=p_A\,\psi(g)$ for $g\in G^{\circ}(\C)$, hence
\[
F_{M,\omega,\sigma}(g\cdot\comp)=\frac{u}{p_A}\,F_{A,\omega_A,\sigma_A}(g\cdot\comp)\qquad\text{for all }g\in G^{\circ}(\C).
\]
Lemma~\ref{lem:orbit}(c), with $r=1$, yields $u/p_A\in\Qbar$. Hence $u\in\Qbar^{\times}e^{\beta}$. \qed

\subsection{Proof of Theorem \ref{thm:alg}}
Let $L_0=S$, with period $p_0=\sqrt{\pi}$, and $L_i=E(\beta_i)$, with period $p_i=e^{\beta_i}$, for $1\leq i\leq s$. Let $J=\{1,\dots,s\}$ in case (i) and $J=\{0,1,\dots,s\}$ in case (ii); in both cases $u$ is algebraic over $k(p_j:j\in J)$. We may assume $u\neq 0$. By Theorem~\ref{thm:CHH}(c), $u=\langle\sigma,\comp(\omega)\rangle$ is a period of a motive $M=H^n(X,Y,f)$ with $X$ smooth and $Y$ a divisor with strict normal crossings. Let
\[
N=M\oplus\bigoplus_{j\in J}L_j,\qquad G=G_N,
\]
and let $\lambda_j\colon G\to\Gm$ be the character by which $G$ acts on $\RB(L_j)$. Fix generators of $\RdR(L_j)$ and $\RB(L_j)^{\vee}$ with period $p_j$, let $F_j\in\mathcal{O}(T_N)$ be the corresponding function and $F_0'=F_{M,\omega,\sigma}$, and put $\phi(g)=F_0'(g\cdot\comp)=\langle\sigma,g\,\comp(\omega)\rangle$. By~\eqref{eq:coeff}, $F_j(g\cdot\comp)=p_j\lambda_j(g)$.

\smallskip
\noindent\emph{Step 1: $\phi$ is algebraic over the field generated by the $\lambda_j$.} Let $P\in k[x,(y_j)_{j\in J}]$ be such that $P(u,(p_j))=0$ and $P(x,(p_j))\neq 0$ as a polynomial in $x$. The function $P(F_0',(F_j))$ vanishes at $\comp$; by Lemma~\ref{lem:orbit}(b),
\[
P\bigl(\phi(g),(p_j\lambda_j(g))_{j\in J}\bigr)=0\qquad\text{for all }g\in G^{\circ}(\C).
\]
The polynomial $P(x,(p_j\lambda_j))$, with coefficients in the field $\C(G^{\circ})$ of rational functions on $G^{\circ}_{\C}$, is non-zero, since its specialisation at $g=1$ is $P(x,(p_j))$. Hence $\phi$ is algebraic over the subfield $K=\C(\lambda_j:j\in J)$ of $\C(G^{\circ})$.

\smallskip
\noindent\emph{Step 2: $\phi$ is a linear combination of characters.} Let $H\subseteq G^{\circ}_{\C}$ be the intersection of the kernels of the $\lambda_j$, $j\in J$, and $H^{\circ}$ its identity component, a normal subgroup of $G^{\circ}_{\C}$. For $h\in H^{\circ}(\C)$, right translation by $h$ is an automorphism of the field $\C(G^{\circ})$ which fixes $K$; it maps $\phi$ to a root of the minimal polynomial of $\phi$ over $K$. So the orbit of $\phi$ under $H^{\circ}(\C)$ is finite, the stabiliser of $\phi$ is a closed subgroup of finite index of the connected group $H^{\circ}$, and $\phi$ is invariant under $H^{\circ}$. Thus $\phi$ is a regular function on $Q=G^{\circ}_{\C}/H^{\circ}$. The characters $\lambda_j$ define a homomorphism from $Q$ to a torus with finite kernel $H/H^{\circ}$; hence $Q$ is a torus, its character group $X^{*}(Q)$ is a group of characters of $G^{\circ}_{\C}$ which contains the group $\Lambda$ generated by the restrictions of the $\lambda_j$ as a subgroup of finite index, and
\[
\phi=\sum_{\psi\in\Psi}c_{\psi}\,\psi
\]
for a finite set $\Psi\subseteq X^{*}(Q)$ and non-zero complex numbers $c_{\psi}$.

\smallskip
\noindent\emph{Step 3: identification of the characters.} Fix $\psi\in\Psi$. There are integers $d\geq 1$ and $m_j$, $j\in J$, such that $\psi^{d}=\theta|_{G^{\circ}}$, where $\theta=\prod_{j\in J}\lambda_j^{m_j}$ is the character by which $G$ acts on the Betti realisation of the rank one motive $L=\bigotimes_{j\in J}L_j^{\tens m_j}$. By Lemma~\ref{lem:coeff}(b), $\psi$ is a constituent of $\RB(M)\tens\C$, hence of $\RB(A)\tens\C$ for some simple subquotient $A$ of $M$. By Lemma~\ref{lem:clifford}(c), $G^{\circ}$ acts on $\RB(A)$ through $\psi$. Consequently $G^{\circ}$ acts trivially on the Betti realisation of $A^{\tens d}\tens L^{\vee}$: this motive has a finite Galois group, and by Lemma~\ref{lem:finite} and Proposition~\ref{prop:weights} we get
\[
d\ast w(A)=w(L)=\{m_0\},
\]
where we put $m_0=0$ in case (i). So $w(A)$ consists of a single integer $a$ with $da=m_0$, and $a\geq 0$ by Proposition~\ref{prop:effective}(a); in case (i), $a=0$. Put $\gamma=\frac1d\sum_{i=1}^{s}m_i\beta_i\in\Q\beta_1+\dots+\Q\beta_s$ and
\[
L_{\psi}=S^{\tens a}\tens E(\gamma),
\]
a motive of rank one with period $p_{\psi}=\pi^{a/2}e^{\gamma}$. Let $N'$ be the direct sum of $N$ and of the motives $L_{\psi}$, $\psi\in\Psi$, let $G'=G_{N'}$, and let $\lambda_{\psi}$ be the character of $G'$ on $\RB(L_{\psi})$. The group $G'^{\circ}$ maps onto $G^{\circ}$, and we view functions on $G^{\circ}$ as functions on $G'^{\circ}$. Since $L_{\psi}^{\tens d}\cong L$, we have $\lambda_{\psi}^{d}=\theta=\psi^{d}$ on $G'^{\circ}$, and therefore $\lambda_{\psi}=\psi$ on $G'^{\circ}$, as in the proof of Lemma~\ref{lem:clifford}(c).

\smallskip
\noindent\emph{Step 4: conclusion.} Let $F_{\psi}\in\mathcal{O}(T_{N'})$ be the function attached to generators of $\RdR(L_{\psi})$ and $\RB(L_{\psi})^{\vee}$ with period $p_{\psi}$, so that $F_{\psi}(g\cdot\comp)=p_{\psi}\,\psi(g)$ for $g\in G'^{\circ}(\C)$. Then
\[
F_{M,\omega,\sigma}(g\cdot\comp)=\sum_{\psi\in\Psi}\frac{c_{\psi}}{p_{\psi}}\,F_{\psi}(g\cdot\comp)\qquad\text{for all }g\in G'^{\circ}(\C),
\]
and the functions $g\mapsto F_{\psi}(g\cdot\comp)$ are linearly independent, being non-zero multiples of distinct characters. By Lemma~\ref{lem:orbit}(c), applied to $N'$, the numbers $b_{\psi}=c_{\psi}/p_{\psi}$ are algebraic. Evaluating at $g=1$ gives
\[
u=\sum_{\psi\in\Psi}b_{\psi}\,\pi^{a_{\psi}/2}e^{\gamma_{\psi}},
\]
with $a_{\psi}=0$ in case (i). This proves (i) and (ii). The last assertions of the theorem follow, since an element of $\Pexp$ which is algebraic over the fraction field of one of the two rings is algebraic over a field as in (i) or (ii), and since $\Qbar[\sqrt{\pi}]\subseteq\Pexp$ consists of numbers which are algebraic over $\Qbar(\pi)$. \qed

\section{Examples and complements}\label{s:examples}

\subsection{A table of weights}
Table~\ref{tab:weights} lists the motives behind the numbers of Corollary~\ref{cor:examples}, with their weights computed from Proposition~\ref{prop:weights}. Here $f_{\lambda}=-\frac{\lambda}{2}(x-\frac1x)$ on $\Gm$, for $\lambda\in k^{\times}$; this function is finite, and
\begin{equation}\label{eq:bessel}
\frac{1}{2\pi i}\oint_{|x|=1}e^{\frac{\lambda}{2}(x-\frac1x)}\,\frac{dx}{x}=J_0(\lambda)
\end{equation}
\cite[Example~1.1.5]{FJ}. The motive $M(\gamma)$ is the Euler--Mascheroni motive of \cite[\S 12.8]{FJ}, and $K_{\alpha}=H^1(\Gm,\{1,\alpha\})$ is the Kummer motive of $\alpha\in k^{\times}\setminus\{1\}$; both are extensions of $\Q(-1)$ by $\Q(0)$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
number & motive & weights\\
\midrule
$e^{\beta}$, $\beta\in\Qbar$ & $E(\beta)$ & $0$\\
$\sqrt{\pi}$ & $S=H^1(\A^1,x^{2})$ & $1$\\
$\Gamma(j/n)$, $0<j<n$ & $H^1(\A^1,x^{n})$ & $1$\\
$2\pi i\,J_0(\lambda)$ & $H^1(\Gm,f_{\lambda})$ & $1$\\
$2\pi i$ & $\Q(-1)=H^1(\Gm)$ & $2$\\
$\gamma$;\ \ $\log\alpha$ & $M(\gamma)$;\ \ $K_{\alpha}$ & $0,\ 2$\\
\midrule
$1/(2\pi i)$ & $\Q(1)$ & $-2$\\
$\Gamma(j/n)/(2\pi i)$ & $H^1(\A^1,x^{n})(1)$ & $-1$\\
$J_0(\lambda)$ & $H^1(\Gm,f_{\lambda})(1)$ & $-1$\\
\bottomrule
\end{tabular}
\medskip
\caption{Some periods, motives and weights.}\label{tab:weights}
\end{table}

\subsection{Proof of Corollary \ref{cor:examples}, (1)--(4)}
We assume \EPC.

(1) The number $\pi^{s}$ is algebraic over $\Q(\pi)$. By Theorem~\ref{thm:alg} it is an exponential period if and only if it belongs to $\Qbar[\sqrt{\pi}]$. As $y=\sqrt{\pi}$ is transcendental, an identity $y^{2s}=P(y)$ with $P\in\Qbar[y]$ holds if and only if $2s\in\Z_{\geq 0}$.

(2) An element of $\Pexp\cap\Qbar(\pi)$ is algebraic over $\Qbar(\pi)$, hence lies in $\Qbar[y]\cap\Qbar(y^{2})=\Qbar[y^{2}]=\Qbar[\pi]$. Let now $u\in\Pexp\cap\Qbar(e)$. By Theorem~\ref{thm:alg}(i) with $s=1$ and $\beta_1=1$, there are an integer $d\geq 1$ and a Laurent polynomial $R\in\Qbar[x,x^{-1}]$ such that $u=R(e^{1/d})$. As $e^{1/d}$ is transcendental and $u\in\Qbar(e)$, the Laurent polynomial $R$ is a rational function of $x^{d}$, hence a Laurent polynomial in $x^{d}$, and $u\in\Qbar[e,e^{-1}]$. Since $\pi$ and $e$ are transcendental, $1/(\pi+1)\notin\Qbar[\pi]$, and $1/(e+1)$ and $\tanh 1=(e^{2}-1)/(e^{2}+1)$ are not in $\Qbar[e,e^{-1}]$. Finally $\tan 1=-i(e^{2i}-1)/(e^{2i}+1)$ lies in $\Qbar(e^{i})$; if it were an exponential period, Theorem~\ref{thm:alg}(i) with $\beta_1=i$ would give $\tan 1=R(e^{i/d})$ for some $d\geq 1$ and some Laurent polynomial $R$, and the transcendence of $e^{i/d}$ would imply that $x^{2d}+1$ divides $x^{2d}-1$ in $\Qbar[x,x^{-1}]$, which is absurd.

(3) By Theorem~\ref{thm:units}, the map $\beta\mapsto e^{\beta}$ from $\Qbar$ to $\Pexp^{\times}/\Qbar^{\times}$ is surjective; it is injective by the Hermite--Lindemann theorem. The numbers $\pi$ and $\sqrt{\pi}$ are not units by (1), $e+1$ is not a unit by (2), $\Gamma(a)$ is not a unit by (4), and $\gamma$ and $\log 2$ are not units by (5).

(4) Let $n\geq 2$ be a denominator of $a$. By the functional equation, $\Gamma(a)$ is a rational multiple of some $\Gamma(j/n)$ with $0<j<n$, and by the reflection formula $1/\Gamma(a)$ is an algebraic multiple of $\Gamma(1-a)/\pi$. Hence $1/\Gamma(a)$ and $\Gamma(a)/\pi$ are non-zero periods of $H^1(\A^1,x^{n})(1)$. The function $x^{n}$ is proper, so this motive has $w=\{-1\}$ by Proposition~\ref{prop:weights}, and Theorem~\ref{thm:weights} applies. Similarly, by~\eqref{eq:bessel}, $J_0(\lambda)$ is a period of $H^1(\Gm,f_{\lambda})(1)$, which has $w=\{-1\}$ because $f_{\lambda}$ is proper, and $J_0(\lambda)\neq 0$ since this number is transcendental by Siegel's theorem \cite{Sh}; the same applies to $I_0(\lambda)=J_0(i\lambda)$. On the other hand $2\pi i\,J_0(\lambda)$ is a period of $H^1(\Gm,f_{\lambda})$, hence an exponential period. \qed

\subsection{Extensions: Euler's constant and logarithms}
Let $\theta$ be either $\gamma$ or $\log\alpha$, where $\alpha\in\Qbar^{\times}$ is not a root of unity and $\log\alpha$ is any determination of the logarithm, and let $E_{\theta}$ be the motive $M(\gamma)$, resp.\ $K_{\alpha}$. In both cases $E_{\theta}$ is a non-split extension
\[
0\to\Q(0)\to E_{\theta}\to\Q(-1)\to 0 ,
\]
and there are bases $(e_1,e_2)$ of $\RB(E_{\theta})$ and $(\omega_1,\omega_2)$ of $\RdR(E_{\theta})$, with $e_1$ and $\omega_1$ in the realisations of the subobject $\Q(0)$, such that
\[
\comp(\omega_1)=e_1,\qquad \comp(\omega_2)=\theta\,e_1+2\pi i\,e_2 .
\]
For $M(\gamma)$ this is \cite[Proposition~12.8.7]{FJ} and the computation of periods in \cite[\S 12.8]{FJ}. For $K_{\alpha}$ the exact sequence comes from (M1), the periods are $\int_1^{\alpha}dx/x=\log\alpha$ and $\oint dx/x=2\pi i$, and the extension is non-split because its Hodge realisation is the Kummer extension attached to $\alpha$, which splits only if $\alpha$ is a root of unity (compare the end of the proof of \cite[Proposition~12.8.7]{FJ}). As in \cite[Corollary~12.8.8]{FJ}, the Galois group of $E_{\theta}$ is then the connected group
\[
G_{E_{\theta}}=\Bigl\{\begin{pmatrix}1&b\\0&a\end{pmatrix}\Bigr\}\cong\Ga\rtimes\Gm ,
\]
where $g\,e_1=e_1$ and $g\,e_2=b(g)e_1+a(g)e_2$, and $a=\chi$ is the character of $\Q(-1)$. With $\sigma_1,\sigma_2$ the dual basis of $(e_1,e_2)$, the matrix coefficients attached to $\theta$ and to $2\pi i$ are
\begin{equation}\label{eq:unipotent}
\langle\sigma_1,g\,\comp(\omega_2)\rangle=\theta+2\pi i\,b(g),\qquad \langle\sigma_2,g\,\comp(\omega_2)\rangle=2\pi i\,a(g).
\end{equation}

\begin{proposition}\label{prop:extensions}
Assume \EPC, and let $\theta$ be as above.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For every integer $m\geq 1$, the number $\theta/\pi^{m}$ is not an exponential period.
\item $1/\theta\notin\Pexp[1/\pi]$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $v\in\Pexp$ and $m\in\Z$ be such that either $v=\theta/(2\pi i)^{m}$ with $m\geq 1$, or $\theta v=(2\pi i)^{m}$ with $m\geq 0$; we must derive a contradiction. Write $v=\langle\sigma,\comp(\omega)\rangle$ as a period of $M=H^n(X,Y,f)$ with $X$ smooth and $Y$ a divisor with strict normal crossings, let $N=M\oplus E_{\theta}$, $G=G_N$, and $\phi(g)=\langle\sigma,g\,\comp(\omega)\rangle$ for $g\in G^{\circ}(\C)$. The homomorphism $G^{\circ}\to G_{E_{\theta}}$ is surjective, because $G\to G_{E_{\theta}}$ is surjective and $G_{E_{\theta}}$ is connected. By Lemma~\ref{lem:orbit}(b) and~\eqref{eq:unipotent}, for all $g\in G^{\circ}(\C)$,
\[
\phi(g)\,(2\pi i)^{m}a(g)^{m}=\theta+2\pi i\,b(g)\qquad\text{resp.}\qquad \bigl(\theta+2\pi i\,b(g)\bigr)\,\phi(g)=(2\pi i)^{m}a(g)^{m}.
\]
In the second case, choose $g$ with $b(g)=-\theta/(2\pi i)$: the left-hand side vanishes and the right-hand side does not. In the first case, let $h\in G^{\circ}(\C)$ with $a(h)=1$ and $b(h)=1$. Since $a(gh)=a(g)$ and $b(gh)=b(g)+1$, we get
\[
\phi(gh)-\phi(g)=(2\pi i)^{1-m}a(g)^{-m}.
\]
Hence $R(\phi)$ contains the character $\chi^{-m}|_{G^{\circ}}$, which is thus a constituent of $\RB(M)\tens\C$ by Lemma~\ref{lem:coeff}(a). It is also the constituent of $\RB(\Q(m))\tens\C$. By Lemma~\ref{lem:common}, $-2m\in w(M)$, which contradicts Proposition~\ref{prop:effective}(a).
\end{proof}

Part (5) of Corollary~\ref{cor:examples} is the case $\theta\in\{\gamma,\log 2\}$ of Proposition~\ref{prop:extensions}.

\begin{remark}
The argument for (b) shows more generally that, under \EPC, a period $\langle\sigma,\comp(\omega)\rangle$ of an exponential motive $M$ whose matrix coefficient $g\mapsto\langle\sigma,g\,\comp(\omega)\rangle$ vanishes at some point of $G_M^{\circ}(\C)$ is not a unit of $\Pexp[1/\pi]$. By Rosenlicht's theorem, the units of $\Pexp[1/\pi]$ are therefore periods whose matrix coefficient is a multiple of a character of the connected Galois group; see Question~\ref{q:units}.
\end{remark}

\begin{remark}\label{rem:classical}
Assume the stronger form \cite[Conjecture~8.2.6]{FJ} of the period conjecture, which implies Conjecture~\ref{conj:EPC}. By \cite[Proposition~12.1.4]{FJ}, $e^{\beta}$ is then not a classical period for $\beta\in\Qbar\setminus\{0\}$. Since $\Per\subseteq\Pexp$, Theorem~\ref{thm:units} shows that the units of the ring $\Per$ of classical periods are then the non-zero algebraic numbers.
\end{remark}

\section{Results which do not depend on the period conjecture}\label{s:uncond}

\subsection{Gamma values: Chudnovsky's theorems}

\begin{proof}[Proof of Proposition \ref{prop:uncond}]
By the functional equation, $R_N$ is generated by the numbers $\Gamma(j/N)$ with $0<j<N$. Put $y=\Gamma(1/2)=\sqrt{\pi}$. The reflection and duplication formulas give
\begin{gather*}
\Gamma(\tfrac23)=\frac{2}{\sqrt3}\,\frac{\pi}{\Gamma(\tfrac13)},\qquad
\Gamma(\tfrac34)=\sqrt2\,\frac{\pi}{\Gamma(\tfrac14)},\qquad
\Gamma(\tfrac16)=\frac{\sqrt3}{2^{1/3}}\,\frac{\Gamma(\tfrac13)^{2}}{\sqrt{\pi}},\qquad
\Gamma(\tfrac56)=\frac{2^{4/3}}{\sqrt3}\,\frac{\pi^{3/2}}{\Gamma(\tfrac13)^{2}} .
\end{gather*}
Let $x=\Gamma(1/3)$ if $N\in\{3,6\}$ and $x=\Gamma(1/4)$ if $N=4$; for $N=2$ we put $x=1$ and only the transcendence of $\pi$ is needed. By Chudnovsky's theorems \cite{Ch} (see also \cite{Wa}), for $N\neq 2$ the numbers $x$ and $\pi$ are algebraically independent over $\Q$; hence so are $x$ and $y$, and the monomials $x^{i}y^{j}$, $(i,j)\in\Z^{2}$, are linearly independent over $\Qbar$. By the formulas above, $R_N$ is generated over $\Qbar$ by algebraic multiples of the following monomials:
\[
\begin{array}{ll}
N=2: & y;\\
N=3: & x,\ x^{-1}y^{2};\\
N=4: & x,\ y,\ x^{-1}y^{2};\\
N=6: & x,\ y,\ x^{2}y^{-1},\ x^{-1}y^{2},\ x^{-2}y^{3}.
\end{array}
\]
Therefore $R_N$ is the span of the monomials $x^{i}y^{j}$ with $(i,j)$ in the submonoid $\Sigma_N\subseteq\Z^{2}$ generated by the corresponding exponents. All these generators satisfy $i+j=1$, so that $\deg(x^{i}y^{j})=i+j$ defines a grading of $R_N$ by non-negative integers for which $R_N^{(0)}=\Qbar$, the numbers $\Gamma(j/N)$, $0<j<N$, have degree $1$, and $\pi=y^{2}$ has degree $2$. (For $N=3$ we have $\pi=x\cdot x^{-1}y^{2}\in R_3$.)

(ii) In a domain graded by non-negative integers, the units are homogeneous of degree $0$. (i) follows from (ii), since $\pi$ is transcendental. (iii) Let $u\in R_N$ be algebraic over $\Qbar(\pi)$. Since $u$ is a Laurent polynomial in $x$ and $y$, and $x$ is transcendental over $\Qbar(y)$, we have $u\in\Qbar[y,y^{-1}]$. The monomial $y^{j}$ belongs to $R_N$ if and only if $(0,j)\in\Sigma_N$, that is, if and only if $j\geq 0$ when $N$ is even, and $j\geq 0$ is even when $N=3$.
\end{proof}

\begin{remark}
The grading of $R_N$ is the weight grading: $\Gamma(a)$ has weight $1$ for $a\in\Q\setminus\Z$, and $\pi$ has weight $2$ (Table~\ref{tab:weights}). For general $N$, the structure of the ring generated by the numbers $\Gamma(a)$, $a\in\frac1N\Z$, depends on Lang's conjecture on the transcendence degree of the field which they generate, itself a consequence of the exponential period conjecture \cite[\S 1.3]{FJ}. Likewise, the Lindemann--Weierstrass theorem shows unconditionally that the units of the ring $\Qbar[e^{\beta}:\beta\in\Qbar]$, which is the group algebra of $(\Qbar,+)$, are the numbers $\alpha e^{\beta}$.
\end{remark}

\subsection{Logarithms and exponentials: Schanuel's conjecture}
Schanuel's conjecture asserts that if the complex numbers $z_1,\dots,z_m$ are linearly independent over $\Q$, then the field $\Q(z_1,\dots,z_m,e^{z_1},\dots,e^{z_m})$ has transcendence degree at least $m$ over $\Q$. A proof has been announced in \cite{OS}; see \S\ref{ss:comments}. Let
\[
\mathcal{L}=\{\lambda\in\C:\ e^{\lambda}\in\Qbar\}
\]
be the $\Q$-vector space of logarithms of algebraic numbers. It contains $\pi i$, and its elements are classical periods.

\begin{proposition}\label{prop:schanuel}
Assume Schanuel's conjecture. Let $R_{\log}\subseteq\Pexp$ be the $\Qbar$-algebra generated by $\sqrt{\pi}$, by the logarithms of algebraic numbers and by the numbers $e^{\beta}$ with $\beta\in\Qbar$, and let $(\lambda_j)_{j\in J}$ be a basis of a complement of $\Q\,\pi i$ in $\mathcal{L}$. Then $R_{\log}$ is the polynomial ring in the variables $\sqrt{\pi}$ and $\lambda_j$, $j\in J$, over the ring $A=\Qbar[e^{\beta}:\beta\in\Qbar]$, and $A$ is the group algebra of $(\Qbar,+)$. Consequently:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $1/\pi\notin R_{\log}$;
\item the units of $R_{\log}$ are the numbers $\alpha e^{\beta}$ with $\alpha\in\Qbar^{\times}$ and $\beta\in\Qbar$;
\item the elements of $R_{\log}$ which are algebraic over $\Qbar(\pi)$ form the ring $\Qbar[\sqrt{\pi}]$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $(\beta_i)_{i\in I}$ be a basis of the $\Q$-vector space $\Qbar$, and put $y=\sqrt{\pi}$. We claim that, for every integer $d\geq 1$, the numbers
\[
y,\qquad \lambda_j\ \ (j\in J),\qquad e^{\beta_i/d}\ \ (i\in I)
\]
are algebraically independent over $\Qbar$. It suffices to prove this for finitely many indices, say $j_1,\dots,j_t$ in $J$ and $i_1,\dots,i_s$ in $I$. The $s+t+1$ numbers $\beta_{i_1}/d,\dots,\beta_{i_s}/d$, $\lambda_{j_1},\dots,\lambda_{j_t}$ and $\pi i$ are linearly independent over $\Q$: by the Hermite--Lindemann theorem, $\Qbar\cap\mathcal{L}=\{0\}$, so that a linear relation with rational coefficients between them splits into a relation between the $\beta_i$ and a relation between $\pi i$ and the $\lambda_j$, and these are trivial. By Schanuel's conjecture, the field generated over $\Q$ by these $s+t+1$ numbers and their exponentials has transcendence degree at least $s+t+1$. Since the numbers $\beta_i/d$, $e^{\lambda_j}$ and $e^{\pi i}$ are algebraic, the $s+t+1$ numbers $e^{\beta_{i}/d}$, $\lambda_{j}$ and $\pi i$ are algebraically independent; as $\pi i=iy^{2}$, the same holds with $y$ in place of $\pi i$. This proves the claim.

Every element of $\mathcal{L}$ is a $\Q$-linear combination of $\pi i=iy^{2}$ and of the $\lambda_j$, and every finite subset of $\Qbar$ is contained, for a suitable $d$, in the group generated by the numbers $\beta_i/d$. Hence $R_{\log}$ is spanned over $\Qbar$ by the numbers
\[
y^{a}\,\prod_{j}\lambda_j^{n_j}\,e^{\beta}\qquad(a\geq 0,\ n_j\geq 0\text{ almost all zero},\ \beta\in\Qbar),
\]
and by the claim these numbers are linearly independent over $\Qbar$. This is the first assertion.

The ring $A$ is the union of the Laurent polynomial rings $\Qbar[e^{\pm\beta_i/d}:i\in I']$, where $d\geq 1$ and $I'\subseteq I$ is finite; in such a ring the units are the monomials multiplied by non-zero constants. Hence $A$ is a domain whose units are the numbers $\alpha e^{\beta}$, and (ii) follows because the units of a polynomial ring over a domain are the units of this domain. Since $\pi=y^{2}$ is not a unit, we get (i). Finally, by the claim, the fraction field of $R_{\log}$ is a union of purely transcendental extensions of $\Qbar(y)$, so $\Qbar(y)$ is algebraically closed in it. An element of $R_{\log}$ which is algebraic over $\Qbar(\pi)$ therefore belongs to $\Qbar(y)\cap A[y,\lambda_j:j\in J]=\Qbar[y]$, which proves (iii).
\end{proof}

\begin{remark}\label{rem:EA}
If the statements of \cite{EA} and of \cite{ZY,St} recalled in \S\ref{ss:comments} hold, the same argument shows that $1/\pi$ does not belong to the ring $\Per[e^{\beta}:\beta\in\Qbar]$ generated by the classical periods and the exponentials of algebraic numbers. Indeed, by \cite{EA} the numbers $e^{\beta}$, $\beta\in\Qbar$, are then linearly independent over the fraction field of $\Per$, so that an identity $1/\pi=\sum_{\beta}p_{\beta}e^{\beta}$ with $p_{\beta}\in\Per$ forces $1/\pi=p_0\in\Per$, in contradiction with \cite{ZY,St}. These manuscripts have not been verified; the remark only records what they would imply for the question of this note.
\end{remark}

\section{Questions}\label{s:questions}

\begin{question}\label{q:units}
What are the units of the ring $\Pexp[1/\pi]$ of periods of all exponential motives? This group contains $\Qbar^{\times}$, the numbers $e^{\beta}$ with $\beta\in\Qbar$ and, by the reflection formula, the numbers $\Gamma(a)$ with $a\in\Q\setminus\Z$. Is it generated by them, assuming \EPC? The gamma motives and the abelianisation of the motivic Galois group studied in \cite[Chapter~13]{FJ} should be relevant.
\end{question}

\begin{question}
According to \cite[Proposition~12.1.5]{FJ}, whose proof is only sketched in the available version, \EPC\ should imply that the elements of $\Pexp$ which are algebraic over the ring $\Per$ of classical periods are generated by the values of the gamma function at rational numbers. Theorem~\ref{thm:alg} treats the fields generated by $\pi$ and by exponentials of algebraic numbers. Can the method of Section~\ref{s:proofs} be extended to all of $\Per$?
\end{question}

\begin{question}
Does \EPC\ imply the conjecture of Fischler and Rivoal \cite[Conjecture~1.2]{FR} that the units of the ring $\mathbf{E}$ of values of $E$-functions are the numbers $\alpha e^{\beta}$?
\end{question}

\begin{question}
Can one prove, without the exponential period conjecture, that $1/\pi$ does not belong to some subring of $\Pexp$ which contains $\pi$ and is not covered by Propositions~\ref{prop:uncond} and~\ref{prop:schanuel}, for example $\Qbar[\pi,\gamma]$? This amounts to the statement that $\pi P(\pi,\gamma)\neq 1$ for every polynomial $P$ with algebraic coefficients.
\end{question}

\section*{Acknowledgments}
I am very grateful to Javier Fres\'an. This note originates in a discussion with him in December 2026, in which he told me that $1/\pi$ is expected not to be an exponential period and that no proof of this is known. The note records what the exponential period conjecture has to say about this question. Any error is of course mine alone.

\section*{Use of AI tools}
This work was carried out with substantial assistance from the AI system Claude (Anthropic), which was used for the literature search, for the derivation and the drafting of the proofs and of the manuscript, and for numerical checks of the explicit formulas of Sections~\ref{s:examples} and~\ref{s:uncond}. The author has verified all statements and proofs and takes full responsibility for the content of this note.

\end{document}